\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=1.18in,right=1.18in,top=1.06in,bottom=1.05in,
            headheight=16pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,mathrsfs,booktabs,graphicx,xcolor}
\definecolor{Ink}{HTML}{172F41}
\definecolor{Sea}{HTML}{00675F}
\definecolor{Slate}{HTML}{446173}
\definecolor{Pale}{HTML}{BED0D4}
\usepackage[colorlinks,linkcolor=Sea,urlcolor=Sea,citecolor=Sea,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,unicode=true]{hyperref}
\hypersetup{pdfauthor={Silas Hokanson}}
\makeatletter
\let\journal@bib\thebibliography
\renewcommand{\thebibliography}[1]{%
  \journal@bib{#1}%
  \small\setlength{\itemsep}{3.2pt plus 1pt minus 1pt}%
  \setlength{\parsep}{0pt}\setlength{\parskip}{0pt}}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3ex \@plus -1ex \@minus -.2ex}{1.3ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{Ink}\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.5ex \@plus -1ex \@minus -.2ex}{.85ex \@plus .2ex}%
  {\normalfont\large\bfseries\color{Ink}\raggedright}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}%
  {-2.2ex \@plus -.5ex}{.65ex}%
  {\normalfont\normalsize\bfseries\color{Ink}\raggedright}}
\def\ps@journal{%
 \def\@oddhead{\vbox{\hbox to \textwidth{\color{Slate}\sffamily\footnotesize
  \ShortTitle\hfil\thepage}\vskip4pt\hbox to \textwidth{\color{Pale}\rule{\textwidth}{.45pt}}}}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{}\let\@evenfoot\@oddfoot}
\makeatother
\newtheoremstyle{paper}{8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}
 {\itshape}{}{\color{Ink}\bfseries}{.}{.5em}{}
\newtheoremstyle{exampletext}{8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}
 {\normalfont}{}{\color{Ink}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{exampletext}

\newtheorem{remark}[theorem]{Remark}

\providecommand{\TypesetTitle}{\PaperTitle}
\newcommand{\PaperFront}{%
 \thispagestyle{empty}
 \noindent{\color{Sea}\rule{.145\linewidth}{2.5pt}}\par
 \vspace{1.25em}
 {\color{Ink}\raggedright\fontsize{23}{26.4}\selectfont\bfseries\noindent\TypesetTitle\par}
 \vspace{1.0em}
 \noindent{\color{Slate}\sffamily\PaperByline}\par
 \vspace{1.1em}
 \begingroup
 \setlength{\leftskip}{.04\linewidth}
 \setlength{\rightskip}{.04\linewidth}
 \noindent{\color{Sea}\sffamily\bfseries\small Abstract}\par
 \vspace{.32em}
 \noindent\PaperAbstract\par
 \endgroup
 \vspace{.65em}
 \noindent{\color{Pale}\rule{\linewidth}{.5pt}}\par
 \vspace{.42em}}
\usepackage{alltt}
\newcommand{\PaperTitle}{Large sum-free subsets of sets of integers: a stretched-exponential gain}
\newcommand{\ShortTitle}{Large sum-free subsets: a stretched-exponential gain}
\newcommand{\PaperByline}{Silas Hokanson, with GPT 6.3 Astra, Gemini Neon and Claude}
\newcommand{\PaperAbstract}{%
We prove that for every $0<\alpha<1/5$ and every sufficiently large $N$,
every set of $N$ integers contains a sum-free subset with at least
$N/3+\exp((\log N)^\alpha)$ elements. The subset consists of the
elements that one dilation sends into the open middle third of the
circle. The additional terms in earlier lower bounds were at most powers
of $\log N$. The proof shows that a sum of dilates of the Fourier series
of the middle third, with distinct frequencies, cannot be bounded below by
$-C\exp((\log N)^\alpha)$. Such a bound would yield a nonnegative
majorant, with small Fourier coefficients, of a sparse exponential sum
with integer coefficients. We rule out such majorants with a reflection
inequality for high Fourier moments, a structured subset and almost
periods from additive combinatorics, and a random walk whose steps are
drawn from a moment measure. The same argument gives
$\log\max_{|z|=1}|\prod_{i=1}^N(1-z^{m_i})|\ge\exp((\log N)^\alpha)$ for
distinct positive integers $m_i$ and $0<\alpha<1/9$. Both bounds have
been formalized in Lean~4, the first without the statement that one
dilation suffices.}
\renewcommand{\TypesetTitle}{Large sum-free subsets\\of sets of integers:\\a stretched-exponential gain}

\hypersetup{pdftitle={\PaperTitle}}
\begin{document}
\pagestyle{journal}
\PaperFront
\newcommand{\T}{\mathbb{T}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\e}{e}
\newcommand{\one}{\mathbf 1}
\newcommand{\mob}{\mu_{\mathrm{M}}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Spec}{\mathcal S}
\newcommand{\Err}{\mathcal E}

\section{Introduction}\label{sf:intro}

A set \(B\) of integers is \emph{sum-free} if \(x+y\notin B\) for all
\(x,y\in B\); the case \(x=y\) is included. For a finite set
\(A\subset\Z\) let \(s(A)\) denote the largest size of a sum-free subset
of \(A\), and for \(N\ge1\) let \(S(N)=\min\{s(A):A\subset\N,\ |A|=N\}\),
where \(\N=\{1,2,\ldots\}\). Our main theorem allows arbitrary integers,
including \(0\).

Erd\H{o}s \cite{sf-erdos65} proved that \(S(N)\ge N/3\). His argument is
an average over dilations: if \(\theta\) is uniform on \(\T=\R/\Z\), each
nonzero integer \(a\) satisfies \(a\theta\in(1/3,2/3)\) modulo one with
probability \(1/3\), and for every \(\theta\) the set of \(a\in A\) with
this property is sum-free, because the sum of two points of
\((1/3,2/3)\) lies in \((2/3,4/3)\), which is disjoint from
\((1/3,2/3)\) modulo one. Alon and Kleitman \cite{sf-ak90} obtained
\(S(N)\ge(N+1)/3\), and Bourgain \cite{sf-bourgain97} obtained
\(S(N)\ge(N+2)/3\) for \(N\ge3\). In the other direction Eberhard, Green
and Manners \cite{sf-egm14} proved \(S(N)\le N/3+o(N)\), so the constant
\(1/3\) cannot be improved. The order of magnitude of \(S(N)-N/3\) is
Erd\H{o}s Problem \#792 \cite{sf-bloom}, and whether \(S(N)-N/3\) tends
to infinity was Problem~1 in Green's list of open problems
\cite{sf-green}. Bedert \cite{sf-bedert25} answered that question by
proving \(S(N)\ge N/3+c\log\log N\). Further work is described in
Section~\ref{sf:related}.

Our main result improves the additional term to a stretched exponential
in \(\log N\).

\begin{theorem}\label{sf:main}
For every \(0<\alpha<1/5\) there is \(N_0(\alpha)\) such that every set
\(A\) of \(N\ge N_0(\alpha)\) integers contains a sum-free subset with at
least
\[
 \frac N3+\exp\big((\log N)^\alpha\big)
\]
elements. Moreover the subset can be taken of the form
\(\{a\in A: a\theta\in(1/3,2/3)\bmod 1\}\) for some \(\theta\in\R\).
\end{theorem}

For large \(N\) the additional term exceeds every fixed power of
\(\log N\). The value of \(N_0(\alpha)\) is not computed, and we make no
claim at \(\alpha=1/5\).

The same argument gives a second result, on products of distinct
binomials of the kind studied by Erd\H{o}s and Szekeres
\cite{sf-es59}.

\begin{theorem}\label{sf:products}
For every \(0<\alpha<1/9\) there is \(N_0(\alpha)\) such that for all
distinct positive integers \(m_1,\ldots,m_N\) with \(N\ge N_0(\alpha)\),
\[
 \log\max_{|z|=1}\Big|\prod_{i=1}^N(1-z^{m_i})\Big|
 \ \ge\ \exp\big((\log N)^\alpha\big).
\]
\end{theorem}

Both theorems are consequences of a one-sided estimate for sums of
dilates of certain Fourier series. Let \(a:\N\to[-1,1]\) be completely
multiplicative with \(a(1)=1\), extend it to nonzero integers by
\(a(n)=a(|n|)\), and put
\[
 \Psi_a(x)=\sum_{n\ne0}\frac{a(n)}{|n|}\,\e(nx)
 =2\sum_{n\ge1}\frac{a(n)}n\cos(2\pi nx)\qquad\text{in }L^2(\T),
\]
where \(\e(x)=e^{2\pi ix}\). We write \(\chi_3\) for the real character
modulo \(3\): \(\chi_3(n)\) equals \(0,1,-1\) according as
\(n\equiv0,1,2\pmod 3\).

\begin{theorem}\label{sf:engine}
Let \(a\) be as above, let \(C>0\), and let \(\alpha>0\) satisfy
\(9\alpha<1\), or \(5\alpha<1\) if \(a=\chi_3\). There is
\(N_0=N_0(\alpha,C)\) with the following property. Let
\(N\ge N_0\), \(H=\log N\), let \(m_1,\ldots,m_N\) be distinct positive
integers and let \(b_1,\ldots,b_N\) be integers with \(1\le|b_i|\le2\).
Then the function \(F=\sum_{i=1}^Nb_i\Psi_a(m_i\,\cdot)\) satisfies
\[
 \operatorname*{ess\,sup}F> C\exp(H^\alpha)
 \qquad\text{and}\qquad
 \operatorname*{ess\,inf}F<-C\exp(H^\alpha).
\]
\end{theorem}

For \(a=\chi_3\) one has
\(\one_{(1/3,2/3)}-1/3=-\frac{\sqrt3}{2\pi}\Psi_{\chi_3}\) almost
everywhere (Lemma~\ref{sf:identities}), so a lower bound for
\(-\operatorname{ess\,inf}F\) is a lower bound for the excess of one
dilation over the average \(N/3\). For \(a\equiv1\) one has
\(\Psi_1(x)=-2\log|1-\e(x)|\), which gives Theorem~\ref{sf:products}.
The deductions are in Section~\ref{sf:deduce}.

\subsection{Outline of the proof}\label{sf:outline}

Suppose that \(K+\sigma F\ge0\) almost everywhere for a sign \(\sigma\)
and \(K=C\exp(H^\alpha)\). Put \(b_{\pm m_i}=b_i\) and \(b_n=0\)
otherwise, and \(B(x)=\sum_nb_n\e(nx)\). The coefficients of \(F\) are
divisor sums of \(b\), and a truncated M\"obius inversion writes \(B\) as
a short combination of dilates of \(F\) plus a small error. Taking
absolute values gives a nonnegative function \(G\ge|B|\) with
\(\widehat G(0)=\exp(O(H^\alpha))\) and nonzero coefficients bounded by
divisor sums. To bound those divisor sums we first compress the
frequencies: an \(L^1\) estimate against a dissociated set and a lattice
argument with Cramer's rule replace the \(m_i\) by distinct integers of
size at most \(\exp\exp(O(H^\alpha))\) without changing the relevant
moments. The nonzero coefficients of \(G\) are then \(O(H^{2\alpha})\), and
\(O(H^\alpha)\) when \(a=\chi_3\), where the divisor sums vanish at
integers with a prime factor \(p\) for which \(\chi_3(p)\in\{0,-1\}\)
(Section~\ref{sf:majorant}).

The core of the proof (Section~\ref{sf:obstruction}) shows that such a
majorant cannot exist when its nonzero coefficients are at most
\(\kappa H^\gamma\) with \(\alpha+4\gamma<1\). Positivity and H\"older's
inequality give large additive energy for the support \(X\) of \(b\),
hence a structured subset \(E\subset X\). Almost periods in the style of
Croot and Sisask give a Fej\'er-type kernel \(W\) whose coefficients are
at least \(1/4\) on about \(N\exp(-O(H^{4\alpha}))\) frequencies. With
\(f=G*W\) (or \((G+W)*W\)) and \(q\approx H^{1-\alpha}/\log H\), the
probability measure \(\mu\propto\widehat f^{\,q}\) has no large atom. A
reflection inequality (Lemma~\ref{sf:reflection}), applied to the odd
functions \((B\sin(2\pi t\,\cdot))*W\), shows that for every centre
\(t\) the integer weights satisfy \(b_{t+n}=b_{t-n}\) except on a set of
\(\mu\)-measure \(\exp(-cH^{1-\alpha-2\gamma}/\log H)\). A random walk with
steps distributed as \(\mu\) then keeps the walker inside \(X\) for a very
long time, while a plateau in its return probabilities produces a set
\(U\) on which the walk's law is nearly uniform. Occupation densities of
\(X\) along translates of \(2\cdot U\) are then close to \(0\) or \(1\),
cannot switch, and must vanish because \(X\) is finite. This contradicts
the persistence of the walk.

The reflection inequality comes from an elementary bound for signed
elementary symmetric polynomials, proved with a tridiagonal matrix
(Lemma~\ref{sf:symmetric}). The proof includes its own versions of the
Balog--Szemer\'edi--Gowers argument, the Pl\"unnecke--Ruzsa inequality
in Petridis' form, and the almost-periodicity lemma. Otherwise it uses
textbook facts: Hoeffding's inequality, Cramer's rule, Bernstein
polynomials, the Fourier series of \(\log|1-\e(x)|\), Chebyshev's and
Mertens' estimates for primes, and partial summation.

\subsection{Related work}\label{sf:related}

\emph{Lower bounds.} After the results of Erd\H{o}s \cite{sf-erdos65},
Alon and Kleitman \cite{sf-ak90} and Bourgain \cite{sf-bourgain97}
quoted above, Bedert \cite{sf-bedert25} proved
\(S(N)\ge N/3+c\log\log N\), using \(L^1\)-estimates for trigonometric
series. On 9 September 2026 Bedert posted a proof claim on the forum
page of Erd\H{o}s Problem \#792 \cite{sf-bedert-claim}, stating the bound
\(S(N)\ge N/3+(\log N)^{1/3-o(1)}\); the entry describes the linked
write-up as AI-generated. We have not examined that write-up and cite the
bound only as a claim. Han and Zhong \cite{sf-hz} proved, in a preprint
of November 2026, that every set of \(N\ge2\) positive integers has a
dilation placing at least \(N/3+c\sqrt{\log N}\) of its elements in
\([1/3,2/3)\) modulo one. Their bound holds for every \(N\ge2\), whereas
Theorem~\ref{sf:main} concerns only sufficiently large \(N\). For large
\(N\) the additional term \(\exp((\log N)^\alpha)\) is larger than
\(c\sqrt{\log N}\) and larger than \((\log N)^{1/3-o(1)}\).

\emph{Upper bounds.} Eberhard, Green and Manners \cite{sf-egm14} proved
\(S(N)\le N/3+o(N)\). Zhang \cite{sf-zhang} constructed, for every large
\(n\), a set of \(n\) positive integers bounded by \(n^2\) whose largest
sum-free subset has at most \(n/3+O(n/\log n)\) elements. Our bound is
consistent with both.

\emph{The cosine problem.} Bedert's work on the Chowla cosine problem
\cite{sf-bedert-chowla} proves that every set \(A\) of positive
integers satisfies \(\min_x\sum_{a\in A}\cos(ax)\le-|A|^{1/5-o(1)}\). One
of its devices is to multiply a function bounded below by \(-K\) by the
nonnegative phases \(1\pm\sin(2\pi tx)\); see Sections 5--7 of
\cite{sf-bedert-chowla}. The
reflection inequality of Section~\ref{sf:reflect} was motivated by this
device; it replaces boundary estimates for a set by exchangeability of a
moment measure.

\emph{Products of binomials.} Erd\H{o}s and Szekeres \cite{sf-es59}
studied \(\max_{|z|=1}|\prod_{i=1}^n(1-z^{a_i})|\). As recorded by
Bourgain and Chang \cite{sf-bc}, Erd\H{o}s and Szekeres proved the lower
bound \(\sqrt{2n}\) for this maximum, and Bourgain and Chang proved
stronger lower bounds for distinct exponents under density or
arithmetic-diameter hypotheses. Tang \cite{sf-tang} improved the general
lower bound to \(2\sqrt n\). In notes posted on 21--22 December 2026,
Olev \cite{sf-olev2,sf-olev3} obtained constants slightly larger than
\(2\) in this bound, for all \(n\ge2\), when each \(2\)-adic valuation
below the largest one occurs at most two, respectively three, times
among the exponents. Theorem~\ref{sf:products} needs only
that the exponents are distinct. We are not aware of an earlier lower
bound of the form \(\exp\exp((\log n)^\alpha)\) for the maximum in that
generality.

\emph{Tools.} The structured-subset step follows Balog and Szemer\'edi
\cite{sf-bs} and Gowers \cite{sf-gowers}; the sumset bound follows
Petridis \cite{sf-petridis} and Ruzsa (see \cite[Ch.~2]{sf-tv}); the
almost periods follow Croot and Sisask \cite{sf-cs}; the moment bound for
dissociated sums is a form of Rudin's inequality \cite{sf-rudin}. We give
complete proofs of the versions we use.

\subsection{Organization}
Section~\ref{sf:prelim} fixes notation and collects elementary facts.
Section~\ref{sf:reflect} proves the reflection inequality.
Section~\ref{sf:additive} proves the additive-combinatorial lemmas.
Section~\ref{sf:obstruction} proves that majorants with small
coefficients do not exist (Proposition~\ref{sf:noMajorant}).
Section~\ref{sf:majorant} constructs such a majorant from a one-sided
bound, proving Theorem~\ref{sf:engine}. Section~\ref{sf:deduce} deduces
Theorems~\ref{sf:main} and \ref{sf:products}. Section~\ref{sf:remarks}
lists variants that we do not claim. Section~\ref{sf:lean} describes the
Lean formalization.

\section{Notation and elementary facts}\label{sf:prelim}

\subsection{Conventions}
All logarithms are natural. \(\T=\R/\Z\) carries Haar probability
measure, \(\e(x)=e^{2\pi ix}\), and for \(g\in L^1(\T)\) we write
\(\widehat g(n)=\int_\T g(x)\e(-nx)\,dx\) and
\(\|g\|_p=(\int_\T|g|^p)^{1/p}\). A \emph{trigonometric polynomial} is a
finite sum \(\sum_nc_n\e(nx)\). Convolution is
\((g*h)(x)=\int_\T g(y)h(x-y)\,dy\), so
\(\widehat{g*h}=\widehat g\,\widehat h\). If \(h\) is a trigonometric
polynomial and \(g\in L^1(\T)\), then \(g*h\) is a trigonometric
polynomial with the same frequencies as \(h\). A function \(g\) on
\(\T\) is even if \(g(-x)=g(x)\) and odd if \(g(-x)=-g(x)\). A real even
\(g\) has real coefficients with \(\widehat g(-n)=\widehat g(n)\); a real
odd \(g\) has purely imaginary coefficients.

For finite \(Y,Z\subset\Z\) we write \(|Y|\) for the cardinality,
\(Y\pm Z=\{y\pm z\}\), \(jY=Y+\cdots+Y\) (\(j\) summands) with
\(0Y=\{0\}\), and \(\one_Y\) for the indicator function. For a function
\(\nu\) on \(\Z\) and \(Y\subset\Z\) we write \(\nu(Y)=\sum_{y\in Y}\nu(y)\).
The additive energy of \(Y\) is
\(\mathsf E(Y)=|\{(y_1,y_2,y_3,y_4)\in Y^4:y_1+y_2=y_3+y_4\}|\). We write
\(\tau(n)\) for the number of positive divisors of \(n\),
\(\sigma_{-1}(n)=\sum_{s\mid n}s^{-1}\), \(\mob\) for the M\"obius function
and \(p\) for primes. Divisors are positive. For a sign \(\sigma\in\{\pm1\}\)
and real \(z\) we write \(z_-=\max(0,-z)\), so that \(|z|=z+2z_-\).

Sections~\ref{sf:obstruction} and \ref{sf:majorant} each use their own
parameters; within each section a letter has one meaning. In
Section~\ref{sf:obstruction}, \(N\) is the size of a symmetric set \(X\);
in Section~\ref{sf:majorant}, \(N\) is the number of positive
frequencies.

\subsection{Arithmetic facts}

We use three textbook estimates for primes, valid for \(x\ge2\) with
absolute constants \(c_\theta,c_{M},c_{M}'\) (see \cite[Ch.~XXII]{sf-hw}):
\begin{equation}\label{sf:mertens}
 \sum_{p\le x}\log p\le c_\theta x,\qquad
 \sum_{p\le x}\frac{\log p}p\le\log x+c_{M},\qquad
 \sum_{p\le x}\frac1p\le\log\log x+c_{M}'.
\end{equation}

\begin{lemma}\label{sf:divisor}
For every \(n\ge1\), \(\tau(n)\le2\sqrt n\) and \(\tau(n)\le9n^{1/4}\).
\end{lemma}

\begin{proof}
The divisors of \(n\) come in pairs \(\{s,n/s\}\) with
\(\min(s,n/s)\le\sqrt n\), which gives the first bound. For the second,
\(\tau(n)/n^{1/4}=\prod_{p^k\parallel n}(k+1)p^{-k/4}\). For \(p\ge17\)
each factor is at most one, since \(p^{k/4}>2^k\ge k+1\). For
\(p=2,3,5,7,11,13\) the largest values of \((k+1)p^{-k/4}\) are less than
\(2.53,\ 1.76,\ 1.35,\ 1.23,\ 1.10,\ 1.06\) (attained at
\(k=5,3,2,1,1,1\)), and their product is less than \(9\).
\end{proof}

\begin{lemma}\label{sf:chisum}
There is an absolute constant \(c_\chi\) such that
\(\sum_{p\le x}\chi_3(p)/p\le c_\chi\) for all \(x\ge2\).
\end{lemma}

\begin{proof}
Let \(s=1+1/\log x\) and \(L(s)=\sum_{n\ge1}\chi_3(n)n^{-s}\). Since
\(S(y)=\sum_{n\le y}\chi_3(n)\in\{0,1\}\) for all \(y\ge1\), partial
summation gives \(L(s)=\sum_{n\ge1}S(n)(n^{-s}-(n+1)^{-s})\le1\). By
complete multiplicativity \(L(s)=\prod_p(1-\chi_3(p)p^{-s})^{-1}>0\), and
\[
 \log L(s)=\sum_p\chi_3(p)p^{-s}+\sum_p\sum_{k\ge2}\frac{\chi_3(p)^k}{kp^{ks}}
 \ge\sum_p\chi_3(p)p^{-s}-\sum_p\frac1{p(p-1)}
 \ge\sum_p\chi_3(p)p^{-s}-1 .
\]
Hence \(\sum_p\chi_3(p)p^{-s}\le1\). Next,
\[
 \sum_{p\le x}\frac{\chi_3(p)}p-\sum_p\frac{\chi_3(p)}{p^s}
 \le\sum_{p\le x}\frac{1-p^{-1/\log x}}p+\sum_{p>x}p^{-s}.
\]
Since \(1-p^{-1/\log x}\le\log p/\log x\), the first sum is at most
\(1+c_M/\log 2\) by \eqref{sf:mertens}. For the second, with
\(\vartheta(y)=\sum_{p\le y}\log p\), partial summation and
\eqref{sf:mertens} give
\[
 \sum_{p>x}p^{-s}\le\frac1{\log x}\int_{x}^\infty y^{-s}\,d\vartheta(y)
 \le\frac{s}{\log x}\int_x^\infty\vartheta(y)y^{-s-1}\,dy
 \le\frac{c_\theta s}{\log x}\cdot\frac{x^{1-s}}{s-1}
 =\frac{c_\theta s}{e}\le c_\theta .
\]
Thus the lemma holds with \(c_\chi=2+c_M/\log2+c_\theta\).
\end{proof}

\begin{lemma}\label{sf:primes}
There is an absolute constant \(c_P\) such that for all \(Y\ge16\) and all
integers \(1\le n\le Y\),
\[
 \sigma_{-1}(n)\le c_P\log\log Y
 \qquad\text{and}\qquad
 \prod_{p\mid n,\ \chi_3(p)=1}\Big(1+\frac2{p-1}\Big)\le c_P\log\log Y .
\]
\end{lemma}

\begin{proof}
Put \(x=\log Y\ge2\). Since \(\sigma_{-1}(n)\le\prod_{p\mid n}(1-1/p)^{-1}
=\prod_{p\mid n}(1+1/(p-1))\), both quantities are at most products of
factors \(1+2/(p-1)\) over sets of primes dividing \(n\). The number of
primes \(p>x\) dividing \(n\) is less than \(\log n/\log x\le x/\log x\),
and for each such \(p\) (which is at least \(3\)) the factor is at most
\(1+3/x\). These primes contribute at most
\((1+3/x)^{x/\log x}\le e^{3/\log 2}<e^5\). For the primes \(p\le x\) we
use \(\frac1{p-1}=\frac1p+\frac1{p(p-1)}\) and
\(\sum_p\frac1{p(p-1)}\le1\). In the first case,
\(\prod_{p\le x}(1+\frac1{p-1})\le\exp(\sum_{p\le x}\frac1p+1)\le
e^{c_M'+1}\log x\). In the second case, \(2/p=(1+\chi_3(p))/p\) when
\(\chi_3(p)=1\), and \((1+\chi_3(p))/p\ge0\) for every \(p\), so
\[
 \prod_{p\le x,\ \chi_3(p)=1}\Big(1+\frac2{p-1}\Big)
 \le\exp\Big(\sum_{p\le x}\frac{1+\chi_3(p)}p+2\Big)
 \le e^{c_M'+c_\chi+2}\log x
\]
by \eqref{sf:mertens} and Lemma~\ref{sf:chisum}. Take
\(c_P=e^{5+c_M'+c_\chi+2}\).
\end{proof}

\subsection{Analytic and probabilistic facts}

\begin{lemma}[Hoeffding \cite{sf-hoeffding}]\label{sf:hoeffding}
If \(Y_1,\ldots,Y_d\) are independent random variables with values in
\([0,1]\) and common mean \(\bar y\), then for every \(\eta>0\),
\(\PP\big(|d^{-1}\sum_iY_i-\bar y|>\eta\big)\le2e^{-2d\eta^2}\).
\end{lemma}

\begin{lemma}\label{sf:bernstein}
Let \(B_0>0\), let \(Q\ge1\) be an integer and let
\(\phi:[-B_0,B_0]\to\R\) be \(1\)-Lipschitz. There is a real polynomial
\(P\) of degree at most \(Q\) with \(|P(z)-\phi(z)|\le B_0/\sqrt Q\) for
\(|z|\le B_0\).
\end{lemma}

\begin{proof}
Put \(g(y)=\phi(2B_0y-B_0)\) on \([0,1]\), a \(2B_0\)-Lipschitz function,
and let \(\mathcal B g(y)=\sum_{k=0}^Qg(k/Q)\binom Qky^k(1-y)^{Q-k}\) be its
Bernstein polynomial. If \(\xi\) is binomial with parameters \(Q,y\), then
\(|\mathcal Bg(y)-g(y)|\le\EE|g(\xi/Q)-g(y)|\le2B_0\EE|\xi/Q-y|\le
2B_0\sqrt{y(1-y)/Q}\le B_0/\sqrt Q\). Take
\(P(z)=\mathcal Bg((z+B_0)/(2B_0))\).
\end{proof}

A finite set \(\{v_1,\ldots,v_r\}\) of positive integers is
\emph{dissociated} if \(\sum_j\epsilon_jv_j\ne0\) for every
\(\epsilon\in\{-1,0,1\}^r\setminus\{0\}\).

\begin{lemma}\label{sf:rudin}
Let \(\{v_1,\ldots,v_r\}\) be dissociated, \(\epsilon_j\in\{\pm1\}\) and
\(S(x)=\sum_{j=1}^r\epsilon_j\cos(2\pi v_jx)\). Then
\(\|S\|_p\le\sqrt{epr}\) for every even integer \(p\ge2\).
\end{lemma}

\begin{proof}
Let \(s>0\). By convexity \(e^{sy}\le\cosh s+y\sinh s\) for
\(|y|\le1\); both sides are positive. Hence
\(e^{\pm sS(x)}\le\prod_j(\cosh s\pm\epsilon_j\sinh s\cos(2\pi v_jx))\).
Expanding the product, every term other than \((\cosh s)^r\) contains
\(\prod_{j\in J}\cos(2\pi v_jx)=2^{-|J|}\sum_{\eta\in\{\pm1\}^J}
\e(\sum_{j\in J}\eta_jv_jx)\) for some nonempty \(J\), which has mean zero
by dissociativity. So \(\int e^{\pm sS}\le(\cosh s)^r\le e^{rs^2/2}\).
Since \(\cosh y\ge y^p/p!\) for even \(p\),
\(\int S^p\le p!\,s^{-p}\int\cosh(sS)\le p!\,s^{-p}e^{rs^2/2}\). With
\(s^2=p/r\) and \(p!\le p^p\) this is at most \((epr)^{p/2}\).
\end{proof}

\begin{lemma}\label{sf:identities}
Let \(I_0=(1/3,2/3)\subset\T\). Almost everywhere on \(\T\),
\[
 \one_{I_0}(x)-\frac13=-\frac{\sqrt3}{2\pi}\Psi_{\chi_3}(x),
 \qquad
 \Psi_1(x)=-2\log|1-\e(x)| .
\]
\end{lemma}

\begin{proof}
Both sides of each identity are in \(L^2(\T)\), so it suffices to compare
Fourier coefficients. The constant terms vanish (for the second identity,
\(\int_\T\log|1-\e(x)|dx=0\)). For \(n\ne0\), the set \(I_0\) is
symmetric under \(x\mapsto1-x\), so
\(\widehat{\one_{I_0}}(n)=\int_{1/3}^{2/3}\cos(2\pi nx)dx
=\frac{\sin(4\pi n/3)-\sin(2\pi n/3)}{2\pi n}
=\frac{(-1)^n\sin(\pi n/3)}{\pi n}\), and checking \(n\) modulo \(6\)
shows that \((-1)^n\sin(\pi n/3)=-\frac{\sqrt3}2\chi_3(|n|)\operatorname{sgn}(n)\).
Hence \(\widehat{\one_{I_0}}(n)=-\frac{\sqrt3}{2\pi}\chi_3(|n|)/|n|\).
For the second identity, for \(0<\varrho<1\) we have
\(-2\log|1-\varrho\e(x)|=2\sum_{n\ge1}\varrho^n\cos(2\pi nx)/n\). As
\(\varrho\to1\) the right side converges in \(L^2\) to \(\Psi_1\), and the
left side converges to \(-2\log|1-\e(x)|\) for every \(x\notin\Z\); an
\(L^2\) limit agrees almost everywhere with a pointwise limit.
\end{proof}

\section{A reflection inequality}\label{sf:reflect}

\begin{lemma}\label{sf:symmetric}
Let \(q\ge4\) and \(r\ge1\) be integers with \(4r\le q\), and let
\(e_{2r}\) be the elementary symmetric polynomial of degree \(2r\) in
\(q\) variables. For all \(y\in[-1,1]^q\),
\[
 e_{2r}(y)\ \ge\ -\Big(\frac{128\,r}q\Big)^r\binom q{2r}.
\]
\end{lemma}

\begin{proof}
The polynomial \(e_{2r}\) is affine in each variable, so its minimum on
the cube is attained at a vertex; let \(y\in\{\pm1\}^q\) and
\(u=\sum_iy_i\). Then \(\sum_jE_jz^j:=\prod_i(1+y_iz)
=(1+z)^{(q+u)/2}(1-z)^{(q-u)/2}\), where \(E_j=e_j(y)\). The function
\(P(z)=\prod_i(1+y_iz)\) satisfies \((1-z^2)P'(z)=(u-qz)P(z)\);
comparing coefficients of \(z^j\),
\[
 (j+1)E_{j+1}=uE_j-(q-j+1)E_{j-1}\qquad(j\ge0,\ E_{-1}=0,\ E_0=1).
\]
Put \(p_j=j!\,E_j\). Then \(p_0=1\), \(p_1=u\) and
\(p_{j+1}=u\,p_j-j(q-j+1)\,p_{j-1}\). This is the recurrence for
\(\det(uI-J_k)\), where \(J_k\) is the \(k\times k\) symmetric
tridiagonal matrix with zero diagonal and off-diagonal entries
\(\beta_j=\sqrt{j(q-j+1)}\), \(1\le j<k\) (expand the determinant along
the last row). Thus \(p_{2r}(u)=\det(uI-J_{2r})\) as polynomials in
\(u\). The eigenvalues of \(J_{2r}\) are real, and each row of \(J_{2r}\)
has absolute row sum at most \(2\max_{j<2r}\beta_j\le2\sqrt{2rq}=:\rho_0\),
so all eigenvalues lie in \([-\rho_0,\rho_0]\). The monic polynomial
\(p_{2r}\) has even degree, so \(p_{2r}(u)\ge0\) for \(|u|\ge\rho_0\), and
\(|p_{2r}(u)|\le(2\rho_0)^{2r}=(32rq)^r\) for \(|u|<\rho_0\). Finally
\(\binom q{2r}(2r)!=q(q-1)\cdots(q-2r+1)\ge(q/2)^{2r}\) as \(2r\le q/2\),
so \(e_{2r}(y)/\binom q{2r}=p_{2r}(u)/(q(q-1)\cdots(q-2r+1))
\ge-(32rq)^r(q/2)^{-2r}=-(128r/q)^r\).
\end{proof}

\begin{lemma}[Reflection inequality]\label{sf:reflection}
Let \(f\) and \(g\) be real trigonometric polynomials with \(f\) even,
\(g\) odd and \(|g(x)|\le f(x)\) for all \(x\in\T\). Let \(q\ge4\) be
even and let \(r\ge1\) be odd with \(4r\le q\). Write
\(a_n=\widehat f(n)\in\R\) and \(Z=\sum_na_n^q\). Then
\[
 \sum_na_n^{q-2r}\,|\widehat g(n)|^{2r}\ \le\ \Big(\frac{128\,r}q\Big)^rZ .
\]
\end{lemma}

\begin{proof}
If \(f\equiv0\) then \(g\equiv0\) and there is nothing to prove.
Otherwise \(a_0=\int f>0\) and \(Z\ge a_0^q>0\). Define \(y=g/f\) where
\(f>0\) and \(y=0\) where \(f=0\); then \(y\) is odd, \(|y|\le1\), and
\(g=fy\) everywhere.

Let \(\Omega=\{x\in\T^q:x_1+\cdots+x_q=0\}\) with its Haar probability
measure, the image of Lebesgue measure on \(\T^{q-1}\) under
\((x_1,\ldots,x_{q-1})\mapsto(x_1,\ldots,x_{q-1},-x_1-\cdots-x_{q-1})\).
Coordinate permutations preserve this measure. For trigonometric
polynomials \(h_1,\ldots,h_q\), expanding each \(h_i\) gives
\begin{equation}\label{sf:subtorus}
 \int_\Omega\prod_{i=1}^qh_i(x_i)=\sum_{n\in\Z}\prod_{i=1}^q\widehat{h_i}(n).
\end{equation}
With all \(h_i=f\), \eqref{sf:subtorus} shows that
\(\prod_if(x_i)/Z\) is a probability density on \(\Omega\); let
\(x\) be distributed according to it. The law of \(x\) is exchangeable.
With \(h_i=g\) for \(i\le2r\) and \(h_i=f\) otherwise, \eqref{sf:subtorus}
gives
\[
 \EE\prod_{i=1}^{2r}y(x_i)=\frac1Z\sum_n\widehat g(n)^{2r}a_n^{q-2r}
 =-\frac1Z\sum_na_n^{q-2r}|\widehat g(n)|^{2r},
\]
because \(\widehat g(n)\) is purely imaginary and \(r\) is odd. By
exchangeability the left side equals
\(\binom q{2r}^{-1}\EE\,e_{2r}(y(x_1),\ldots,y(x_q))\), which is at least
\(-(128r/q)^r\) by Lemma~\ref{sf:symmetric}.
\end{proof}

\section{Additive combinatorics}\label{sf:additive}

\begin{lemma}[Structured subset]\label{sf:bsg}
Let \(X\subset\Z\) be finite with \(|X|=N\ge1\), and let \(D_1\ge1\) with
\(\mathsf E(X)\ge N^3/D_1\). There is \(E\subset X\) with
\[
 |E|\ge\frac N{3D_1},\qquad |E-E|\le10^{10}D_1^{10}|E| .
\]
\end{lemma}

\begin{proof}
For \(x\in\Z\) let \(\varrho(x)=|\{(y,y')\in X^2:y-y'=x\}|\), so
\(\sum_x\varrho(x)=N^2\) and \(\sum_x\varrho(x)^2=\mathsf E(X)\). Let
\(\delta_0=1/(2D_1)\) and \(S_0=\{x:\varrho(x)\ge\delta_0N\}\). The
differences outside \(S_0\) contribute at most
\(\delta_0N\sum_x\varrho(x)=N^3/(2D_1)\) to \(\mathsf E(X)\); since
\(\varrho\le N\), \(\sum_{x\in S_0}\varrho(x)\ge N^2/(2D_1)=\delta_0N^2\).
Also \(|S_0|\le N^2/(\delta_0N)=N/\delta_0\).

Let \(\Gamma=\{(x,y)\in X^2:x-y\in S_0\}\), a bipartite graph between a
left copy and a right copy of \(X\), with \(|\Gamma|\ge\delta_0N^2\). For
\(y\) in the right copy let \(U(y)=\{x:(x,y)\in\Gamma\}\). Call an ordered
pair \((x,x')\) of left vertices \emph{bad} if they have fewer than
\(\eta_0N\) common neighbours, where \(\eta_0=\delta_0^2/1000\). For
\(y\) uniform, \(\EE|U(y)|\ge\delta_0N\), so \(\EE|U(y)|^2\ge\delta_0^2N^2\),
while the expected number of bad pairs inside \(U(y)\) is less than
\(\eta_0N^2\). Hence some \(y\) has
\(|U_0|^2-100\,b(U_0)\ge0.9\,\delta_0^2N^2\), where \(U_0=U(y)\) and
\(b(U_0)\) is the number of bad pairs in \(U_0\). In particular
\(|U_0|\ge0.94\,\delta_0N\) and \(b(U_0)\le|U_0|^2/100\). Let \(E\) be the
set of \(x\in U_0\) with at most \(|U_0|/4\) bad partners
\(x'\in U_0\). At most \(b(U_0)/(|U_0|/4)\le|U_0|/25\) points are removed,
so \(|E|\ge0.96|U_0|\ge0.9\,\delta_0N\ge N/(3D_1)\).

Let \(x,z\in E\). At least \(|U_0|/2\) points \(y\in U_0\) make both
\((x,y)\) and \((y,z)\) good. For each such \(y\) there are at least
\(\eta_0N\) common neighbours \(u\) of \(x,y\) and at least \(\eta_0N\)
common neighbours \(v\) of \(y,z\), and
\[
 x-z=(x-u)-(y-u)+(y-v)-(z-v)
\]
expresses \(x-z\) as \(s_1-s_2+s_3-s_4\) with \(s_i\in S_0\). Given \(x\)
and \((s_1,\ldots,s_4)\) one recovers \(u=x-s_1\), \(y=u+s_2\),
\(v=y-s_3\). So each element of \(E-E\) has at least
\((|U_0|/2)(\eta_0N)^2\) representations, and distinct elements have
distinct representations. Therefore
\[
 |E-E|\le\frac{2|S_0|^4}{|U_0|\eta_0^2N^2}
 \le\frac{2\cdot10^6N^2}{\delta_0^{8}|U_0|}
 \le\frac{2\cdot10^6}{\delta_0^8}\cdot\frac1{0.94\,\delta_0}\cdot\frac{|E|}{0.9\,\delta_0}
 \le\frac{2.4\cdot10^6}{\delta_0^{10}}\,|E|
 =2.4\cdot10^6\cdot2^{10}D_1^{10}|E|,
\]
using \(N/|U_0|\le1/(0.94\,\delta_0)\) and \(N\le|E|/(0.9\,\delta_0)\).
Since \(2.4\cdot10^6\cdot2^{10}<10^{10}\), this proves the lemma.
\end{proof}

\begin{lemma}[Pl\"unnecke--Ruzsa]\label{sf:pr}
Let \(E\subset\Z\) be finite and nonempty, and \(K_0\ge|E-E|/|E|\). Then
\(|iE-jE|\le K_0^{i+j}|E|\) for all integers \(i,j\ge0\).
\end{lemma}

\begin{proof}
Choose a nonempty \(Y\subset E\) minimizing \(k=|Y-E|/|Y|\); then
\(k\le|E-E|/|E|\le K_0\). We first show \(|Y+C-E|\le k|Y+C|\) for every
finite \(C\subset\Z\), by induction on \(|C|\). For \(C=\emptyset\) both
sides vanish. Let \(C=C'\cup\{c\}\) with \(c\notin C'\) and
\(Y_0=\{y\in Y:y+c\in Y+C'\}\). Then \(Y+C\) is the disjoint union of
\(Y+C'\) and \((Y\setminus Y_0)+c\), so \(|Y+C|=|Y+C'|+|Y|-|Y_0|\). Also
\(Y_0+c-E\subset Y+C'-E\), so
\[
 |Y+C-E|\le|Y+C'-E|+|Y-E|-|Y_0-E|\le k|Y+C'|+k|Y|-k|Y_0|=k|Y+C|,
\]
using \(|Y_0-E|\ge k|Y_0|\) (minimality, or \(Y_0=\emptyset\)). Taking
\(C=-jE\) gives \(|Y-(j+1)E|\le k|Y-jE|\), hence \(|Y-jE|\le k^j|Y|\).
For finite \(U,V\subset\Z\), fixing for each \(w\in U-V\) one
representation \(w=u_w-v_w\), the map \((w,y)\mapsto(u_w-y,\,y-v_w)\) from
\((U-V)\times Y\) to \((U-Y)\times(Y-V)\) is injective, so
\(|U-V||Y|\le|U-Y||Y-V|\). With \(U=iE\), \(V=jE\) and
\(|iE-Y|=|Y-iE|\),
\(|iE-jE|\le k^ik^j|Y|\le K_0^{i+j}|E|\).
\end{proof}

\begin{lemma}[Almost periods]\label{sf:cs}
Let \(E\subset\Z\) be finite and nonempty, and \(K_0\ge2\) with
\(|iE-jE|\le K_0^{i+j}|E|\) for \(i+j\le3\). Put
\(d=\lceil4096\log^3(2K_0)\rceil\). There is a finite set
\(V\subset2E-E\) with \(E\subset V\) such that
\[
 P=\{n\in\Z:\ |V\cap(V+n)|\ge|V|/4\}\quad\text{satisfies}\quad
 |P|\ge\frac{|E|}{2K_0^{2d}} .
\]
\end{lemma}

\begin{proof}
Let \(S=2E-E\), so \(|S|\le K_0^3|E|\), and
\(h(x)=|E|^{-1}|\{y\in E:x-y\in E-E\}|\). Then \(h=1\) on \(E\) and
\(h=0\) off \(S\).

\emph{Level set.} Let \(\ell=\lceil3\log_2K_0\rceil+1\),
\(\eta=1/(8\ell)\) and \(u_k=1/2+2\eta k\) for \(0\le k\le\ell\), so
\(u_\ell=3/4\). If \(|\{h\ge u_k\}|>2|\{h\ge u_{k+1}\}|\) for every
\(k<\ell\), then \(K_0^3|E|\ge|S|\ge|\{h\ge1/2\}|>2^\ell|\{h\ge3/4\}|
\ge2^\ell|E|\), which is false. Fix \(k<\ell\) with
\(|\{h\ge u_k\}|\le2|\{h\ge u_{k+1}\}|\) and put \(u=u_k\),
\(V=\{h\ge u\}\), \(V'=\{h\ge u+2\eta\}\). Then
\(E\subset V'\subset V\subset S\) and \(|V|\le2|V'|\). Since
\(3\log_2K_0+2\le5\log(2K_0)\) for \(K_0\ge2\), we have
\(\eta\ge1/(40\log(2K_0))\).

\emph{Sampling.} For \(\mathbf y=(y_1,\ldots,y_d)\in E^d\) let
\(h_{\mathbf y}(x)=d^{-1}\sum_i\one_{E-E}(x-y_i)\). Call \(x\)
\emph{exceptional} for \(\mathbf y\) if \(|h_{\mathbf y}(x)-h(x)|>\eta\);
exceptional points lie in \(S\). For \(\mathbf y\) uniform in \(E^d\) and
fixed \(x\), Lemma~\ref{sf:hoeffding} bounds the probability that \(x\) is
exceptional by \(2e^{-2d\eta^2}\le2e^{-5\log(2K_0)}\le1/(40K_0^3)\), by
the choice of \(d\) and the lower bound on \(\eta\). So the expected
number of exceptional points is at most \(|E|/20\), and the set
\(\mathcal G\) of tuples with at most \(|E|/10\) exceptional points has
\(|\mathcal G|\ge|E|^d/2\).

\emph{Pigeonhole.} The map \((\mathbf y,a)\mapsto\mathbf y+(a,\ldots,a)\)
sends \(\mathcal G\times E\) into \((E+E)^d\), a set of size at most
\((K_0^2|E|)^d\). Some \(\mathbf z\) has at least
\(|\mathcal G||E|/(K_0^{2d}|E|^d)\ge|E|/(2K_0^{2d})\) preimages, and these
have distinct second coordinates; let \(A_{\mathbf z}\) be the set of
those \(a\) and fix \(a_0\in A_{\mathbf z}\). For \(a\in A_{\mathbf z}\) put
\(\mathbf y^{(a)}=\mathbf z-(a,\ldots,a)\in\mathcal G\) and \(n=a_0-a\).
Then \(\mathbf y^{(a)}=\mathbf y^{(a_0)}+(n,\ldots,n)\), so
\(h_{\mathbf y^{(a)}}(x+n)=h_{\mathbf y^{(a_0)}}(x)\) for all \(x\). If
\(x\) is not exceptional for \(\mathbf y^{(a_0)}\) and \(x+n\) is not
exceptional for \(\mathbf y^{(a)}\), then \(|h(x+n)-h(x)|\le2\eta\); this
fails for at most \(|E|/5\) values of \(x\). For the remaining
\(x\in V'\) we have \(h(x+n)\ge u\), so \(x+n\in V\). Hence
\(|V\cap(V-n)|\ge|V'|-|E|/5\ge\frac45|V'|\ge\frac25|V|\). Since
\(|V\cap(V-n)|=|V\cap(V+n)|\), every \(n\in a_0-A_{\mathbf z}\) lies in
\(P\).
\end{proof}

\section{No positive majorant with small coefficients}\label{sf:obstruction}

\begin{proposition}\label{sf:noMajorant}
Let \(\alpha>0\), \(\gamma\ge\alpha\) and \(\kappa\ge1\) with
\(\alpha+4\gamma<1\). There is \(N_0=N_0(\alpha,\gamma,\kappa)\) with the
following property. Let \(X\subset\Z\setminus\{0\}\) satisfy \(X=-X\) and
\(|X|=N\ge N_0\), let \(H=\log N\), and let \(b:\Z\to\Z\) satisfy
\(b(-n)=b(n)\) for all \(n\), \(1\le|b(n)|\le2\) for \(n\in X\), and
\(b(n)=0\) for \(n\notin X\). Put \(B(x)=\sum_nb(n)\e(nx)\). Then there is
no even real function \(G\in L^2(\T)\) with
\begin{equation}\label{sf:majorantconditions}
 G\ge|B|\ \text{a.e.},\qquad
 \widehat G(0)\le\exp(\kappa H^\alpha),\qquad
 |\widehat G(n)|\le\kappa H^\gamma\quad(n\ne0).
\end{equation}
\end{proposition}

Note that \(5\alpha\le\alpha+4\gamma<1\), so \(4\alpha\le1-\alpha\), and
\(2\alpha+2\gamma\le\alpha+3\gamma<1-\gamma<1\). We use these
inequalities without comment.

\begin{proof}
Suppose that \(G\) satisfies \eqref{sf:majorantconditions}. We derive a
contradiction for \(N\) large. The constants \(c_1,c_2,\ldots\) below are
positive and depend only on \(\alpha,\gamma,\kappa\), and ``for large
\(N\)'' means for \(N\) larger than a bound depending only on
\(\alpha,\gamma,\kappa\). Put \(I=\one_X\); thus \(I(n)=1\) if and only if
\(b(n)\ne0\). The function \(B\) is a real even trigonometric polynomial.
Define
\[
 T=\frac{H^{1-\alpha-2\gamma}}{\log H}.
\]
Since \(\alpha<1-\alpha-2\gamma\), we have \(H^\alpha=o(T)\).

\subsection*{Step 1: a structured subset}
We have \(\|B\|_1\le\int G=\widehat G(0)\le e^{\kappa H^\alpha}\) and
\(\|B\|_2^2=\sum_nb(n)^2\ge N\). Since \(|b|\le2\),
\(\|B\|_4^4=\sum_{n_1+n_2=n_3+n_4}b(n_1)b(n_2)b(n_3)b(n_4)\le16\,\mathsf E(X)\).
H\"older's inequality gives \(\|B\|_2^2\le\|B\|_1^{2/3}\|B\|_4^{4/3}\),
so \(\mathsf E(X)\ge\|B\|_2^6/(16\|B\|_1^2)\ge N^3/D_1\) with
\(D_1=16e^{2\kappa H^\alpha}\). Lemma~\ref{sf:bsg} gives \(E\subset X\), and
we put \(K_0=\max(2,|E-E|/|E|)\). Then
\begin{equation}\label{sf:E}
 |E|\ge Ne^{-c_1H^\alpha},\qquad \log K_0\le c_1H^\alpha,\qquad
 |iE-jE|\le K_0^{i+j}|E|\quad(i,j\ge0),
\end{equation}
the last by Lemma~\ref{sf:pr}. Note that \(I(x)=1\) for \(x\in E\).

\subsection*{Step 2: a kernel}
Let \(V\) and \(P\) be as in Lemma~\ref{sf:cs}. Put
\[
 W(x)=\frac1{|V|}\Big|\sum_{v\in V}\e(vx)\Big|^2,\qquad
 w(n)=\widehat W(n)=\frac{|V\cap(V+n)|}{|V|}.
\]
Then \(W\ge0\) is an even trigonometric polynomial, \(0\le w\le1\),
\(w(0)=1\), \(w(n)\ge1/4\) on \(P\), and \(w\) is supported on
\(D_0:=V-V\subset3E-3E\). Since \(d\log K_0\le c\log^4(2K_0)\), Lemma
\ref{sf:cs} and \eqref{sf:E} give
\begin{equation}\label{sf:P}
 |P|\ge Ne^{-c_2H^{4\alpha}},\qquad |E+D_0|\le|4E-3E|\le K_0^7|E|.
\end{equation}

\subsection*{Step 3: the function \(f\)}
Put \(M=\kappa H^\gamma+1\). For \(\delta\in\{0,1\}\) let
\(G_\delta=G+\delta W\) and \(f_\delta=G_\delta*W\). Each \(f_\delta\) is
a real even trigonometric polynomial supported on frequencies in \(D_0\),
with \(f_\delta\ge0\) (as \(G_\delta\ge0\) and \(W\ge0\)),
\(G_\delta\ge|B|\) a.e., and
\(\widehat{f_\delta}(n)=(\widehat G(n)+\delta w(n))w(n)\). For \(n\ne0\),
\(|\widehat G(n)+\delta w(n)|\le M\). Since
\(\widehat{f_1}(n)-\widehat{f_0}(n)=w(n)^2\ge1/16\) for \(n\in P\), one of
\(|\widehat{f_0}(n)|,|\widehat{f_1}(n)|\) is at least \(1/32\) for each
\(n\in P\). Fix \(\delta\) such that \(|\widehat{f_\delta}(n)|\ge1/32\)
for at least \(|P|/2\) elements \(n\in P\), and write
\(\widetilde G=G_\delta\), \(f=f_\delta\). Then
\begin{equation}\label{sf:fcoef}
 |\widehat f(n)|\le\widehat f(0)\le e^{\kappa H^\alpha}+1,\qquad
 |\widehat f(n)|\le M\,w(n)\quad(n\ne0).
\end{equation}

\subsection*{Step 4: the moment measure and reflection}
Let \(q\) be an even integer nearest to \(H^{1-\alpha}/\log H\); for large
\(N\), \(q\ge8\). Put \(Z=\sum_n\widehat f(n)^q\) and
\(\mu(n)=\widehat f(n)^q/Z\). Then \(\mu\) is a symmetric probability
measure on \(D_0\), and \(Z\ge(|P|/2)32^{-q}\). By \eqref{sf:fcoef} and
\eqref{sf:P}, for large \(N\),
\[
 \mu(0)\le\frac{2(32(e^{\kappa H^\alpha}+1))^q}{|P|}
 \le N^{-1}\exp\big(q(\kappa H^\alpha+5)+c_2H^{4\alpha}\big)\le N^{-1/2},
\]
because \(qH^\alpha=O(H/\log H)\) and \(4\alpha<1\); and for \(n\ne0\),
\(\mu(n)\le M^q/Z\le2(32M)^q/|P|\). Hence
\begin{equation}\label{sf:mu2}
 \sum_n\mu(n)^2\le\mu(0)^2+\max_{n\ne0}\mu(n)
 \le N^{-1}\big(1+2(32M)^qe^{c_2H^{4\alpha}}\big)
 \le N^{-1}e^{c_3H^{1-\alpha}},
\end{equation}
using \(q\log(32M)=O(H^{1-\alpha})\) and \(4\alpha\le1-\alpha\).

Let \(r\) be the largest odd integer with \(r\le q/(1024M^2)\). Since
\(q/M^2\ge(H^{1-\alpha}/\log H-1)/((\kappa+1)^2H^{2\gamma})\), we have
\(r\ge T/(4096(\kappa+1)^2)\) for large \(N\); in particular
\(r\ge1\), and \(4r\le q\). Put
\[
 \varepsilon=2^{-r}\le e^{-c_4T},\qquad c_4=\frac{\log2}{4096(\kappa+1)^2}.
\]

\emph{Claim.} For every \(t\in\Z\),
\begin{equation}\label{sf:reflect5}
 \mu\big(\{n:\ b(t+n)\ne b(t-n)\}\big)\le\varepsilon .
\end{equation}
Indeed, let \(s_t(x)=\sin(2\pi tx)\) and \(g_t=(B\,s_t)*W\). The function
\(Bs_t\) is a real odd trigonometric polynomial with
\(\widehat{Bs_t}(n)=(b(n-t)-b(n+t))/(2i)\), and \(|Bs_t|\le|B|\le
\widetilde G\) a.e. Since \(W\ge0\) is even, \(g_t\) is a real odd
trigonometric polynomial, \(|g_t(x)|\le\int|Bs_t(x-y)|W(y)dy\le f(x)\)
for every \(x\), and \(\widehat{g_t}(n)=w(n)(b(n-t)-b(n+t))/(2i)\). If
\(b(t+n)\ne b(t-n)\), then \(n\ne0\), and since \(b\) is even and
integer-valued, \(|b(n-t)-b(n+t)|=|b(t-n)-b(t+n)|\ge1\); by
\eqref{sf:fcoef}, \(|\widehat{g_t}(n)|\ge w(n)/2\ge|\widehat f(n)|/(2M)\).
Lemma~\ref{sf:reflection} applied to \(f,g_t,q,r\) gives
\[
 (2M)^{-2r}\sum_{n:\,b(t+n)\ne b(t-n)}\widehat f(n)^q
 \le\sum_n\widehat f(n)^{q-2r}|\widehat{g_t}(n)|^{2r}
 \le\Big(\frac{128r}q\Big)^rZ,
\]
so the measure in \eqref{sf:reflect5} is at most
\((512rM^2/q)^r\le2^{-r}\).

\subsection*{Step 5: a random walk that stays in \(X\)}
Let \(a\) be uniform on \(E\) and let \(n_1,n_2,\ldots\) be independent
with law \(\mu\), independent of \(a\).

First, for every \(z\in\Z\),
\begin{equation}\label{sf:onestep}
 \PP\big(I(a+z+2n_1)\ne I(a+z)\big)\le\varepsilon\frac{|E+D_0|}{|E|}
 \le\varepsilon K_0^7\le e^{-c_4T/2}=:\delta_1
\end{equation}
for large \(N\), using \(\log K_0\le c_1H^\alpha=o(T)\). Indeed, the
event implies \(b(t+n_1)\ne b(t-n_1)\) with \(t=a+z+n_1\). The map
\((a,n)\mapsto(t,n)=(a+z+n,n)\) is injective and \(t\) lies in
\(z+E+D_0\), so the probability is at most
\(|E|^{-1}\sum_{t\in z+E+D_0}\mu(\{n:b(t+n)\ne b(t-n)\})\), and
\eqref{sf:reflect5} applies.

Let \(L=\lfloor e^{c_4T/4}\rfloor\) and \(\Sigma_k=n_1+\cdots+n_k\).
Conditioning on \(n_1,\ldots,n_{k-1}\) and applying \eqref{sf:onestep}
with \(z=2\Sigma_{k-1}\) (the variables \(a\) and \(n_k\) are independent
of the condition) gives
\(\PP(I(a+2\Sigma_k)\ne I(a+2\Sigma_{k-1}))\le\delta_1\). Since
\(I(a)=1\), a union bound gives \(\PP(I(a+2\Sigma_k)=0)\le k\delta_1\).
The law of \(\Sigma_{2j}\) is \(\lambda_j:=\mu^{*2j}\). Hence for
\(1\le j\le L\),
\begin{equation}\label{sf:stay}
 \EE_{a\in E}\sum_v\lambda_j(v)\big(1-I(a+2v)\big)\le2L\delta_1
 \le2e^{-c_4T/4}=:\varepsilon_1 .
\end{equation}

\subsection*{Step 6: a plateau of return probabilities}
Let \(\widehat\mu(\theta)=\sum_n\mu(n)\e(-n\theta)\), which is real and
lies in \([-1,1]\). Then \(\lambda_j(x)=\int_\T\widehat\mu(\theta)^{2j}
\e(x\theta)d\theta\), and \(\pi_j:=\lambda_j(0)=\int|\widehat\mu|^{2j}\).
The sequence \((\pi_j)_{j\ge0}\), with \(\pi_0=1\), is nonincreasing,
log-convex by the Cauchy--Schwarz inequality, and
\(\lambda_j(x)\le\pi_j\) for all \(x\). Also
\(\sum_x\lambda_j(x)\lambda_l(x)=\pi_{j+l}\) because \(\lambda_l\) is
symmetric. For fixed \(a\) at most \(N\) values of \(v\) satisfy
\(I(a+2v)=1\); by \eqref{sf:stay} some \(a\) has
\(\lambda_j(\{v:I(a+2v)=1\})\ge1-\varepsilon_1\ge1/2\), so
\(\pi_j\ge1/(2N)\). With \eqref{sf:mu2} and \(\pi_1=\sum_n\mu(n)^2\),
\begin{equation}\label{sf:returns}
 \frac1{2N}\le\pi_j\le\pi_1\le N^{-1}e^{c_3H^{1-\alpha}}\qquad(1\le j\le L).
\end{equation}

Let \(R_0=\lceil H^3\rceil\) and \(k_*=\lfloor\log L/\log R_0\rfloor\); for
large \(N\), \(k_*\ge c_4T/(25\log H)\ge1\). Since
\(\sum_{k<k_*}\log(\pi_{R_0^k}/\pi_{R_0^{k+1}})\le\log(\pi_1/\pi_L)\le
\log2+c_3H^{1-\alpha}\), there is \(k<k_*\) such that, with \(j=R_0^k\)
and \(l=R_0j\le L\),
\begin{equation}\label{sf:Omega}
 \Omega:=\log\frac{\pi_j}{\pi_l}\le\frac{2c_3H^{1-\alpha}\cdot25\log H}{c_4T}
 =c_5H^{2\gamma}\log^2H .
\end{equation}
Since \(2\gamma<1-\alpha-2\gamma\), we have \(\Omega=o(T)\). By
log-convexity the decrements \(\log\pi_i-\log\pi_{i+1}\) are
nonincreasing, so
\(\log(\pi_l/\pi_{l+j})\le j\cdot l^{-1}\log(\pi_0/\pi_l)\le
R_0^{-1}\log(2N)\), and for large \(N\),
\(\pi_{l+j}\ge0.9995\,\pi_l\).

Let \(U=\{x:\lambda_l(x)\ge0.999\,\pi_l\}\). Then \(0\in U=-U\). From
\(\sum_x\lambda_j(x)\lambda_l(x)=\pi_{l+j}\) and \(\lambda_l\le\pi_l\),
\(\lambda_j(U)\cdot0.001\,\pi_l\ge\pi_{l+j}-0.999\,\pi_l\ge0.0005\,\pi_l\),
so \(\lambda_j(U)\ge1/2\) and \(|U|\ge1/(2\pi_j)\). In particular
\(|U|\ge2\) for large \(N\), by \eqref{sf:returns}.

The function \(\rho(x)=(1-\lambda_l(x)/\pi_l)^{1/2}\) is subadditive.
Indeed, with the probability density
\(\varphi=|\widehat\mu|^{2l}/\pi_l\) on \(\T\),
\(1-\lambda_l(x)/\pi_l=\frac12\int|1-\e(x\theta)|^2\varphi(\theta)d\theta\),
so \(\rho(x)\) is the norm in \(L^2(\varphi)\) of
\(\theta\mapsto(1-\e(x\theta))/\sqrt2\). Since
\(|1-\e((x+x')\theta)|\le|1-\e(x\theta)|+|1-\e(x'\theta)|\), Minkowski's
inequality gives \(\rho(x+x')\le\rho(x)+\rho(x')\). On \(U\),
\(\rho\le\sqrt{0.001}\), and \(\rho(-x)=\rho(x)\); hence on \(2U-2U\), \(\rho\le4\sqrt{0.001}<0.13\)
and \(\lambda_l\ge0.98\,\pi_l\ge\pi_l/2\). Since
\(\pi_l=e^{-\Omega}\pi_j\ge e^{-\Omega}/(2|U|)\) and \(\lambda_l\) has
total mass one,
\begin{equation}\label{sf:U}
 \lambda_l(x)\ge\frac{e^{-\Omega}}{4|U|}\quad(x\in2U-2U),\qquad
 |U+U|\le|2U-2U|\le\frac2{\pi_l}\le4e^{\Omega}|U| .
\end{equation}

\subsection*{Step 7: occupation densities}
For every \(t\in\Z\),
\begin{equation}\label{sf:longreflect}
 \PP_{v\sim\lambda_l}\big(I(t+v)\ne I(t-v)\big)\le2l\varepsilon .
\end{equation}
To see this let \(v=\Sigma_{2l}=n_1+\cdots+n_{2l}\). For
\(0\le k\le2l\) put \(x_k=t-(n_1+\cdots+n_k)+(n_{k+1}+\cdots+n_{2l})\),
so \(x_0=t+v\) and \(x_{2l}=t-v\). Then \(x_{k-1}=s_k+n_k\) and
\(x_k=s_k-n_k\), where \(s_k\) is independent of \(n_k\). By
\eqref{sf:reflect5} with centre \(s_k\),
\(\PP(b(x_{k-1})\ne b(x_k))\le\varepsilon\), and
\(I(x)\ne I(x')\) implies \(b(x)\ne b(x')\).

For \(t\in\Z\) put \(p(t)=|U|^{-1}\sum_{x\in U}I(t+2x)\). Let \(x,y\) be
independent and uniform on \(U\), and put \(z=x+y\), \(v=x-y\). The map
\((x,y)\mapsto(z,v)\) is injective, \(z\in U+U\), \(v\in U-U\),
\(t+2x=(t+z)+v\) and \(t+2y=(t+z)-v\). By \eqref{sf:longreflect} with
centre \(t+z\) and \eqref{sf:U}, for each \(z\) the number of
\(v\in U-U\) with \(I(t+z+v)\ne I(t+z-v)\) is at most
\(2l\varepsilon\cdot4|U|e^{\Omega}\). Therefore
\[
 2p(t)(1-p(t))=\PP\big(I(t+2x)\ne I(t+2y)\big)
 \le\frac{|U+U|\cdot8l\varepsilon|U|e^{\Omega}}{|U|^2}
 \le32e^{2\Omega}L\varepsilon\le e^{-c_4T/2}=:\delta_2
\]
for large \(N\), since \(L\varepsilon\le e^{-3c_4T/4}\) and
\(\Omega=o(T)\). As \(\min(p,1-p)\le2p(1-p)\), every \(p(t)\) satisfies
\(p(t)\le\delta_2\) or \(p(t)\ge1-\delta_2\).

There is \(v_*\ne0\) with \(|U\cap(U+v_*)|\ge|U|e^{-\Omega}/8\). Indeed
\(\sum_{v\in U-U}|U\cap(U+v)|=|U|^2\), the term \(v=0\) equals \(|U|\),
and \(|U-U|=|U+U|\le4e^\Omega|U|\), so some \(v_*\ne0\) has
\(|U\cap(U+v_*)|\ge(|U|-1)/(4e^\Omega)\ge|U|e^{-\Omega}/8\). Now
\[
 |p(t+2v_*)-p(t)|\le\frac{|U\setminus(U+v_*)|}{|U|}\le1-\frac{e^{-\Omega}}8
 <1-2\delta_2
\]
for large \(N\). So \(p(t)\) and \(p(t+2v_*)\) lie on the same side, and
by induction \(p(t+2kv_*)\) lies on the same side as \(p(t)\) for all
\(k\ge0\). Since \(X\) is finite, \(p(t+2kv_*)=0\) for large \(k\).
Hence \(p(t)\le\delta_2\) for every \(t\in\Z\).

Finally apply \eqref{sf:stay} with index \(l\le L\). By \eqref{sf:U},
\[
 \begin{aligned}
 \varepsilon_1&\ge\EE_{a\in E}\sum_{v\in U}\lambda_l(v)(1-I(a+2v))
 \ge\frac{e^{-\Omega}}{4|U|}\,\EE_{a\in E}\sum_{v\in U}(1-I(a+2v))\\
 &=\frac{e^{-\Omega}}4\,\EE_{a\in E}(1-p(a))
 \ge\frac{e^{-\Omega}}4(1-\delta_2).
 \end{aligned}
\]
Since \(\varepsilon_1=2e^{-c_4T/4}\) and \(\Omega=o(T)\), this is false
for large \(N\).
\end{proof}

\section{From a one-sided bound to a majorant}\label{sf:majorant}

In this section we prove Theorem~\ref{sf:engine}. Fix \(a\), \(\alpha\)
and \(C\) as there. Put \(\gamma=2\alpha\) in general and \(\gamma=\alpha\)
if \(a=\chi_3\); in both cases \(\gamma\ge\alpha\) and \(\alpha+4\gamma<1\).
Let \(N\) be large, \(H=\log N\), and let \(m_i\), \(b_i\) and \(F\) be as
in Theorem~\ref{sf:engine}. Suppose that one of the two inequalities
fails. Then there are \(\sigma\in\{\pm1\}\) and
\[
 K=Ce^{H^\alpha}
\]
with \(K+\sigma F\ge0\) almost everywhere. We derive a contradiction for
\(N\) larger than a bound depending only on \(\alpha\) and \(C\).

\subsection{Setup}
Put \(b_{\pm m_i}=b_i\) and \(b_n=0\) for other \(n\in\Z\); then
\(\sum_n|b_n|\le4N\). Since \(\Psi_a(mx)=\sum_{k\ne0}a(k)|k|^{-1}\e(kmx)\),
the Fourier coefficients of \(F\) are \(c_0=0\) and
\begin{equation}\label{sf:cn}
 c_n=\widehat F(n)=\sum_{s\mid n}\frac{a(s)}s\,b_{n/s}\qquad(n\ne0),
\end{equation}
with \(c_{-n}=c_n\). As \(\int F=0\) and \(|F|\le(K+\sigma F)+K\),
\(\|F\|_1\le2K\). Since \(\|\Psi_a\|_2^2\le2\zeta(2)<4\),
\(\|F\|_2\le\sum_i|b_i|\|\Psi_a\|_2\le4N\). Put \(R=\lceil N^{20}\rceil\).

\subsection{The large spectrum}
Let \(\Spec=\{v\ge1:|c_v|\ge1/(20H)\}\), a finite set by Parseval.

\begin{lemma}\label{sf:mob}
For each \(i\) there are \(s\le N^6\) and \(v\in\Spec\) with \(m_i=sv\).
\end{lemma}

\begin{proof}
The function \(s\mapsto\mob(s)a(s)/s\) is the Dirichlet inverse of
\(s\mapsto a(s)/s\), because \(a\) is completely multiplicative. So
\eqref{sf:cn} inverts to \(b_m=\sum_{s\mid m}\mob(s)a(s)c_{m/s}/s\) for
\(m\ge1\). Expanding \(c_{m/s}\), the part with \(s>N^6\) equals
\(\sum_{j\mid m}(b_{m/j}/j)\sum_{s\mid j,\,s>N^6}\mob(s)a(s)a(j/s)\), and the
inner sum vanishes unless \(j>N^6\) and is at most \(\tau(j)\le2\sqrt j\)
in absolute value (Lemma~\ref{sf:divisor}). So that part is at most
\(2N^{-3}\sum_n|b_n|\le8N^{-2}\). For \(m=m_i\) we have \(|b_m|\ge1\), hence
\(\sum_{s\mid m,\,s\le N^6}|c_{m/s}|/s\ge1/2\), while
\(\sum_{s\le N^6}1/s\le10H\). So some \(s\le N^6\) dividing \(m\) has
\(|c_{m/s}|\ge1/(20H)\).
\end{proof}

Let \(\{v_1,\ldots,v_r\}\subset\Spec\) be a maximal dissociated subset and
\(\mathbf v=(v_1,\ldots,v_r)\). By maximality, each \(v\in\Spec\) is a
combination \(w\cdot\mathbf v\) with \(w\in\{-1,0,1\}^r\). With
Lemma~\ref{sf:mob}, each \(m_i=u_i\cdot\mathbf v\) with \(u_i\in\Z^r\) and
\(\|u_i\|_\infty\le N^6\).

\begin{lemma}\label{sf:rbound}
\(r\le6\cdot10^6K^2H^3\).
\end{lemma}

\begin{proof}
Let \(S=\sum_j\sgn(c_{v_j})\cos(2\pi v_j\,\cdot)\). Since \(F\) is real and
even, \(\int FS=\sum_j|c_{v_j}|\ge r/(20H)\). Let \(p\) be the even integer
with \(H\le p<H+2\) and \(p'=p/(p-1)\). By H\"older's inequality,
\(\|F\|_{p'}\le\|F\|_1^{1-2/p}\|F\|_2^{2/p}\le2K(4N)^{2/p}\le60K\), and by
Lemma~\ref{sf:rudin}, \(\|S\|_p\le\sqrt{epr}\le2\sqrt{Hr}\) for large
\(N\). Hence \(r/(20H)\le120K\sqrt{Hr}\).
\end{proof}

\subsection{Relabelling}

\begin{lemma}\label{sf:cramer}
Let \(r\ge1\), \(\mathbf v\in\Z^r\setminus\{0\}\) and \(M_0\ge1\). There
is \(\mathbf v'\in\Z^r\) with \(\|\mathbf v'\|_\infty\le(3rM_0)^{2r+1}\)
such that for every \(w\in\Z^r\) with \(\|w\|_\infty\le M_0\),
\(w\cdot\mathbf v=0\) if and only if \(w\cdot\mathbf v'=0\).
\end{lemma}

\begin{proof}
Let \(Z_0=\{w\in\Z^r:\|w\|_\infty\le M_0,\ w\cdot\mathbf v=0\}\) and let
\(w^1,\ldots,w^\varrho\in Z_0\) be a basis of its rational span
\(\Lambda\); then \(\varrho<r\) because \(\mathbf v\ne0\) is orthogonal to
\(\Lambda\). If \(\varrho=0\) let \(k^1,\ldots,k^r\) be the standard basis.
Otherwise let \(A_0\) be the \(\varrho\times r\) matrix with rows \(w^l\),
choose \(\varrho\) columns forming a nonsingular minor \(A_\Pi\), and for
each of the \(r-\varrho\) remaining columns \(f\) let \(k^f\in\Z^r\) have
\(f\)-th entry \(\det A_\Pi\), zero at the other remaining columns, and
pivot entries given by Cramer's rule so that \(A_0k^f=0\). Each entry of
\(k^f\) is, up to sign, a \(\varrho\times\varrho\) minor of \(A_0\), hence
at most \(\varrho!M_0^\varrho\le(rM_0)^r\). The \(k^f\) are independent
and lie in the kernel of \(A_0\), which has dimension \(r-\varrho\); so they
span it.

For \(t\in\{1,\ldots,T\}^{r-\varrho}\) put \(\mathbf v'=\sum_ft_fk^f\).
Every such \(\mathbf v'\) is orthogonal to \(\Lambda\supset Z_0\). Now let
\(\|w\|_\infty\le M_0\) with \(w\cdot\mathbf v\ne0\). Then \(w\notin\Lambda\),
and since \(\Lambda\) is the orthogonal complement of \(\ker A_0\), some
\(w\cdot k^f\ne0\). So \(t\mapsto w\cdot\mathbf v'\) is a nonzero linear
form and vanishes for at most a fraction \(1/T\) of the \(t\). There are at
most \((2M_0+1)^r\) vectors \(w\); with \(T=2(2M_0+1)^r\) some \(t\) works
for all of them. Then
\(\|\mathbf v'\|_\infty\le r\,T(rM_0)^r\le(3rM_0)^{2r+1}\).
\end{proof}

Apply Lemma~\ref{sf:cramer} with \(M_0=R^2N^6\), and put
\(m_i'=|u_i\cdot\mathbf v'|\). Since \(\|u_i\|_\infty\le N^6\le M_0\) and
\(u_i\cdot\mathbf v=m_i\ne0\), each \(m_i'\) is a positive integer. If
\(m_i'=m_j'\) with \(i\ne j\), then \((u_i\mp u_j)\cdot\mathbf v'=0\) for
a sign, and \(\|u_i\mp u_j\|_\infty\le2N^6\le M_0\), so \(m_i=\pm m_j\),
which is impossible. Thus the \(m_i'\) are distinct. By
Lemma~\ref{sf:rbound}, \(\log r\le2H^\alpha+O_C(\log H)\), and
\(\log M_0\le47H\) for large \(N\), so
\[
 \log m_i'\le\log(rN^6)+(2r+1)\log(3rM_0)\le e^{2H^\alpha+O_C(\log H)} .
\]
Put \(D=\max(N^{30},\max_im_i')\). For large \(N\),
\begin{equation}\label{sf:D}
 \log\log(D^3)\le3H^\alpha .
\end{equation}

Let \(F'=\sum_ib_i\Psi_a(m_i'\,\cdot)\).

\begin{lemma}\label{sf:compress}
\(\int_\T(K+\sigma F')_-\le N^{-5}\) for large \(N\).
\end{lemma}

\begin{proof}
Put \(\phi(z)=(K+\sigma z)_-\), a \(1\)-Lipschitz function, and
\[
 F_R(x)=\sum_ib_i\sum_{1\le n\le R}\frac{2a(n)}n\cos(2\pi nm_ix),
\]
and define \(F_R'\) in the same way with \(m_i'\). Then
\[
 \|F-F_R\|_1\le\|F-F_R\|_2\le2N\Big(2\sum_{n>R}n^{-2}\Big)^{1/2}
 \le4NR^{-1/2},
\]
the same holds for \(F'\), and
\(\|F_R\|_\infty,\|F_R'\|_\infty\le B_0:=4N(1+\log R)\).

For \(1\le k\le R\), expand \(F_R^k\) using
\(2\cos(2\pi nm_ix)=\e(nu_i\cdot\mathbf v\,x)+\e(-nu_i\cdot\mathbf v\,x)\).
The integral \(\int F_R^k\) is a sum, over choices of \(k\) triples
\((i_\ell,n_\ell,\epsilon_\ell)\), of products of the coefficients times
the indicator of \(w\cdot\mathbf v=0\), where
\(w=\sum_\ell\epsilon_\ell n_\ell u_{i_\ell}\) has
\(\|w\|_\infty\le kRN^6\le M_0\). Since cosine is even,
\(\cos(2\pi nm_i'x)=\cos(2\pi n\,u_i\cdot\mathbf v'\,x)\), so
\(\int F_R'^k\) is the same sum with \(\mathbf v'\) in place of
\(\mathbf v\). By the choice of \(\mathbf v'\), \(\int F_R^k=\int F_R'^k\)
for \(0\le k\le R\).

Let \(P\) be the polynomial of Lemma~\ref{sf:bernstein} for \(\phi\) on
\([-B_0,B_0]\) with \(Q=R\). Then \(\int P(F_R)=\int P(F_R')\), and
\[
 \int\phi(F')\le\int\phi(F_R')+\|F'-F_R'\|_1
 \le\int\phi(F_R)+\frac{2B_0}{\sqrt R}+\frac{4N}{\sqrt R}
 \le\int\phi(F)+\frac{2B_0+8N}{\sqrt R}.
\]
Here \(\int\phi(F)=0\), and \((2B_0+8N)R^{-1/2}\le N^{-5}\) for large
\(N\).
\end{proof}

\subsection{The majorant}
From now on we work with the labels \(m_i'\). We keep the names \(b_n\)
for the weights, now \(b_{\pm m_i'}=b_i\) and \(b_n=0\) otherwise, \(c_n\)
for the coefficients of \(F'\), given by \eqref{sf:cn} with the new
\(b\), and we put \(X=\{\pm m_i'\}\), \(|X|=2N\), and
\(B(x)=\sum_nb_n\e(nx)\). Let \(f=K+\sigma F'\), so that
\(\int f=K\), \(\int f_-\le N^{-5}\) by Lemma~\ref{sf:compress}, and
\(\int|f|=K+2\int f_-\).

For \(j\ge1\) let \(\vartheta_j=\sum_{s\mid j,\,s\le R}\mob(s)a(s)a(j/s)\).
Then \(\vartheta_j=\one_{j=1}\) for \(j\le R\) and
\(|\vartheta_j|\le\tau(j)\). Writing \(F'(x)=\sum_nb_n\sum_{k\ge1}
a(k)k^{-1}\e(knx)\),
\[
 \sum_{s\le R}\frac{\mob(s)a(s)}s\,F'(sx)
 =\sum_nb_n\sum_{j\ge1}\frac{\vartheta_j}j\,\e(jnx),
\]
so that
\[
 \Err:=B-\sum_{s\le R}\frac{\mob(s)a(s)}sF'(s\,\cdot)
 =-\sum_nb_n\sum_{j>R}\frac{\vartheta_j}j\,\e(jn\,\cdot).
\]
By Lemma~\ref{sf:divisor},
\(\|\Err\|_1\le\|\Err\|_2\le4N(81\sum_{j>R}j^{-3/2})^{1/2}\le51NR^{-1/4}\).
Define
\[
 G=\sum_{s\le R}\frac{|\mob(s)a(s)|}s\big(|f(s\,\cdot)|+K\big)+|\Err| .
\]
This is an even real function in \(L^2(\T)\). Since
\(F'(s\,\cdot)=\sigma(f(s\,\cdot)-K)\), we have \(|F'(sx)|\le|f(sx)|+K\),
and therefore \(G\ge|B|\) almost everywhere.

\emph{Mean.} \(\widehat G(0)=\sum_{s\le R}\frac{|\mob(s)a(s)|}s(2K+2\int f_-)
+\|\Err\|_1\le(1+\log R)(2K+1)+1\le e^{2H^\alpha}\) for large \(N\).

\emph{Nonzero coefficients.} Let \(n\ne0\). Since \(|f|=f+2f_-\) and the
\(n\)-th coefficient of \(f(s\,\cdot)\) is \(\sigma c_{n/s}\) if \(s\mid n\)
and \(0\) otherwise,
\begin{equation}\label{sf:Gn}
 \widehat G(n)=\sigma\sum_{s\mid n,\,s\le R}\frac{|\mob(s)a(s)|}s\,c_{n/s}
 +O\big(N^{-5}\log R+NR^{-1/4}\big),
\end{equation}
and the error term is \(o(1)\). We bound the main term in two ranges.

If \(|n|>D^3\): for \(k\ne0\), a term \(a(s')b_{k/s'}/s'\) of
\eqref{sf:cn} is nonzero only if \(|k|/s'=m_i'\le D\) for some \(i\), and
each \(i\) gives at most one \(s'\), which satisfies \(s'\ge|k|/D\). So
\(|c_k|\le2ND/|k|\), and the main term is at most
\(\sum_{s\le R}s^{-1}\cdot2NDs/|n|\le2NDR/D^3=o(1)\), because
\(D^2\ge N^{60}\).

If \(0<|n|\le D^3\): extending the sum to all \(s\mid n\) changes it by at
most \(\sum_{j\mid n,\,j>R}\tau(j)|b_{n/j}|/j\le2R^{-1/2}\sum_k|b_k|=o(1)\).
The full sum equals
\[
 \sum_{j\mid n}\frac{b_{n/j}}j\,h(j),\qquad
 h(j)=\sum_{s\mid j}|\mob(s)a(s)|\,a(j/s).
\]
In general \(|h(j)|\le\tau(j)\), and
\(\sum_{j\mid n}\tau(j)/j=\sum_{de\mid n}(de)^{-1}\le\sigma_{-1}(|n|)^2\),
so the main term is at most \(2\sigma_{-1}(|n|)^2+o(1)\). If
\(a=\chi_3\), the function \(h\) is multiplicative with
\(h(p^e)=\chi_3(p)^e+|\chi_3(p)|\chi_3(p)^{e-1}\), which is \(2\) when
\(\chi_3(p)=1\) and \(0\) when \(\chi_3(p)\in\{0,-1\}\). Hence
\(\sum_{j\mid n}|h(j)|/j\le\prod_{p\mid n,\,\chi_3(p)=1}(1+2/(p-1))\), and the
main term is at most twice this product plus \(o(1)\).

By Lemma~\ref{sf:primes} with \(Y=D^3\) and \eqref{sf:D}, we obtain for
large \(N\) and all \(n\ne0\)
\[
 |\widehat G(n)|\le
 \begin{cases}
  18c_P^2H^{2\alpha}+1 & \text{in general},\\
  6c_PH^\alpha+1 & \text{if }a=\chi_3 .
 \end{cases}
\]

\subsection{Conclusion}
Let \(\kappa=18c_P^2+2\). For large \(N\), with \(H'=\log|X|=\log(2N)\ge H\),
the function \(G\) satisfies \(G\ge|B|\) a.e.,
\(\widehat G(0)\le\exp(\kappa H'^\alpha)\) and
\(|\widehat G(n)|\le\kappa H'^\gamma\) for \(n\ne0\). The set \(X\) is
symmetric, does not contain \(0\), and \(b\) is even with
\(1\le|b|\le2\) on \(X\) and \(b=0\) off \(X\). This contradicts
Proposition~\ref{sf:noMajorant} with parameters
\((\alpha,\gamma,\kappa)\) once \(2N\ge N_0(\alpha,\gamma,\kappa)\). This
proves Theorem~\ref{sf:engine}; the threshold depends only on
\(\alpha\) and \(C\). \qed

\section{Proofs of Theorems \ref{sf:main} and \ref{sf:products}}\label{sf:deduce}

\begin{proof}[Proof of Theorem~\ref{sf:main}]
Fix \(\alpha<\alpha'<1/5\). Let \(A\) be a set of \(N\) integers,
\(A^*=A\setminus\{0\}\), \(\mathcal M=\{|x|:x\in A^*\}\) and, for
\(m\in\mathcal M\), \(b_m=|\{x\in A^*:|x|=m\}|\in\{1,2\}\). Then
\(N'=|\mathcal M|\ge(N-1)/2\). Let \(I_0=(1/3,2/3)\) and, for
\(\theta\in\T\), \(\mathrm{cnt}(\theta)=|\{x\in A:x\theta\in I_0\}|\).
Since \(0\notin I_0\) and \(\one_{I_0}(-y)=\one_{I_0}(y)\),
Lemma~\ref{sf:identities} gives, for almost every \(\theta\),
\[
 \mathrm{cnt}(\theta)=\sum_{m\in\mathcal M}b_m\one_{I_0}(m\theta)
 =\frac{|A^*|}3-\frac{\sqrt3}{2\pi}F(\theta),\qquad
 F=\sum_{m\in\mathcal M}b_m\Psi_{\chi_3}(m\,\cdot);
\]
here we used that \(\theta\mapsto m\theta\) preserves Haar measure, so an
almost-everywhere identity remains one after composition. By
Theorem~\ref{sf:engine} with \(a=\chi_3\), exponent \(\alpha'\) and
\(C=4\pi/\sqrt3\), for \(N\) large there is a set of positive measure of
\(\theta\) with \(F(\theta)<-C\exp((\log N')^{\alpha'})\), hence with
\[
 \mathrm{cnt}(\theta)>\frac{N-1}3+2\exp\big((\log N')^{\alpha'}\big)
 \ge\frac N3+\exp\big((\log N)^\alpha\big),
\]
since \((\log N')^{\alpha'}\ge(\log N-\log3)^{\alpha'}\ge(\log N)^\alpha+1\)
for large \(N\). Fix such a \(\theta\) and let
\(B=\{x\in A:x\theta\in I_0\}\). If \(x,y\in B\) then \((x+y)\theta\in
I_0+I_0=(2/3,4/3)\), which is disjoint from \(I_0\) modulo one, so
\(x+y\notin B\). Thus \(B\) is sum-free.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sf:products}]
Let \(F=\sum_{i=1}^N\Psi_1(m_i\,\cdot)\). By Lemma~\ref{sf:identities},
\(F(x)=-2\log|\prod_i(1-\e(m_ix))|\) almost everywhere. Theorem
\ref{sf:engine} with \(a\equiv1\), \(b_i=1\), exponent \(\alpha\) and
\(C=2\) gives a set of positive measure on which
\(F<-2\exp((\log N)^\alpha)\), that is
\(\log|\prod_i(1-\e(m_ix))|>\exp((\log N)^\alpha)\). Take \(z=\e(x)\) for
such an \(x\).
\end{proof}

\section{Remarks}\label{sf:remarks}

The following remarks describe possible extensions of the method. We do
not claim them in this paper, and none of them is formalized.

\begin{remark}
The argument of Sections~\ref{sf:obstruction} and \ref{sf:majorant} appears
to allow nonzero integer weights with \(|b_i|\le2(\log N)^\beta\) under the
condition
\(9\alpha+4\beta<1\), or \(5\alpha+4\beta<1\) for \(a=\chi_3\), and the
analogous statement for the character modulo \(4\).
\end{remark}

\begin{remark}
Replacing the middle third by other arcs and \(\chi_3\) by the character
modulo \(4\), or by a combination of dilates of \(\Psi_{\chi_3}\), suggests
gains of the same form for sets with no solutions to \(x_1+\cdots+x_r=
y_1+\cdots+y_h\) for some ratios \(r/h\) (for instance \(r=2h,3h,5h\)),
over the corresponding averages.
\end{remark}

\begin{remark}
If all elements of \(A\) have absolute value at most \(N^{D}\) for a fixed
\(D\), the compression of Section~\ref{sf:majorant} is unnecessary and the
divisor sums are smaller; this suggests that every \(\alpha<1/2\) is
admissible for such sets.
\end{remark}

\begin{remark}
We do not determine the order of \(S(N)-N/3\), we do not claim a gain of
the form \(N^c\) for general sets, we make no claim at \(\alpha=1/5\),
and we do not compute \(N_0(\alpha)\). For small \(N\) the bound of Han
and Zhong \cite{sf-hz} applies and ours says nothing. The exponent
\(1/5\) comes from the condition \(\alpha+4\gamma<1\) of
Proposition~\ref{sf:noMajorant} with \(\gamma=\alpha\).
\end{remark}

\section{Formal verification}\label{sf:lean}

The first assertion of Theorem~\ref{sf:main}, and
Theorem~\ref{sf:products}, have been formalized in Lean~4 (version
4.35.0-rc3) with Mathlib (commit \texttt{5e0c4e52}). The code is at
\url{https://github.com/shok-ing/maths-2026/tree/main/lean/sum-free-subsets}: the modules
\texttt{SumFree.}\(X\) with \(X\) one of \texttt{Defs}, \texttt{Primes},
\texttt{Fourier}, \texttt{Reflect}, \texttt{Walk}, \texttt{Majorant},
\texttt{Main} and \texttt{Axioms}, about 14{,}200 lines in total. The
theorem
\begin{center}
\texttt{SumFree.sum\_free\_subset\_exp\_log\_alpha}
\end{center}
reads (Unicode symbols rendered in \LaTeX):
\begin{small}
\begin{alltt}
theorem sum_free_subset_exp_log_alpha (\(\alpha\) : \(\mathbb{R}\)) (h\(\alpha\)0 : 0 < \(\alpha\))
    (h\(\alpha\)1 : \(\alpha\) < 1 / 5) :
  \(\exists\) N\(\sb{0}\) : \(\mathbb{N}\), \(\forall\) A : Finset \(\mathbb{Z}\), N\(\sb{0}\) \(\le\) A.card \(\to\)
    \(\exists\) B \(\subseteq\) A, IsSumFree B \(\wedge\)
      (A.card : \(\mathbb{R}\)) / 3 + Real.exp ((Real.log (A.card : \(\mathbb{R}\))) ^ \(\alpha\))
        \(\le\) (B.card : \(\mathbb{R}\))
\end{alltt}
\end{small}
Here \texttt{IsSumFree B} is defined as
\(\forall x\in B,\ \forall y\in B,\ x+y\notin B\), with \(x=y\) allowed. The
only hypotheses are the range of \(\alpha\) and the size of \(A\), and
\(A\) may contain \(0\) and negative integers.

The formal statement gives a sum-free subset of the stated size. It does
not state that the subset comes from one dilation, that is, the
``moreover'' clause of Theorem~\ref{sf:main} is not formalized, although
the formal proof constructs the subset in that way.

Theorem~\ref{sf:products} is
\texttt{distinct\_erdos\_szekeres\_exp\_log\_alpha}, which for
\(0<\alpha<1/9\) and every finite set \(S\) of positive integers with
\(|S|\ge N_0\) provides \(z\in\mathbb C\) with \(|z|=1\) and
\(\exp((\log|S|)^\alpha)\le\log|\prod_{m\in S}(1-z^m)|\).

Theorem~\ref{sf:engine} is not stated as a single formal theorem; the
proofs of the two formal theorems above combine the following results in
the cases they need (\(a=\chi_3\) and \(a\equiv1\)).
Proposition~\ref{sf:noMajorant} corresponds to
\texttt{obstruction\_no\_positive\_majorant}, which also allows weights up
to \(2(\log N)^\beta\); the constructions of Section~\ref{sf:majorant}
correspond to \texttt{exists\_mobius\_majorant\_general} and
\texttt{exists\_mobius\_majorant\_chi3}. The reflection inequality in the
formalization (\texttt{krawtchouk\_reflection\_128}) covers finite
trigonometric polynomials only: \(f=\sum_{n\in S}a_n\cos(2\pi nx)\) and
\(g=\sum_{n\in S}c_n\sin(2\pi nx)\) over a finite symmetric set \(S\). It
assumes \(q\ge8\), whereas Lemma~\ref{sf:reflection} assumes \(q\ge4\);
otherwise the generality is the same. In Section~\ref{sf:obstruction} the
lemma is applied only to trigonometric polynomials and with \(q\ge8\).
The remarks of Section~\ref{sf:remarks} are not formalized.

The formalization assumes no published theorem: the results from the
literature that the proof uses, among them the Balog--Szemer\'edi--Gowers
theorem, the Pl\"unnecke--Ruzsa inequality, the almost periods of Croot
and Sisask, Hoeffding's inequality and Rudin's inequality, are proved in
the versions needed. The modules compile with warnings treated as errors,
and the Lean kernel was run a second time on every module with
\texttt{leanchecker}. The module \texttt{SumFree.Axioms} prints the axioms
of the two main theorems, of \texttt{krawtchouk\_reflection\_128}, of
\texttt{obstruction\_no\_positive\_majorant} and of the two majorant
theorems; each list is \texttt{propext}, \texttt{Classical.choice},
\texttt{Quot.sound}. The code contains no \texttt{sorry},
\texttt{native\_decide} or \texttt{axiom} declarations. The file
\texttt{Restate.lean} states the two theorems with Mathlib definitions
only, Theorem~\ref{sf:products} for distinct positive integers
\(m_1,\ldots,m_N\), derives them from the formal theorems, and checks that
no definition of the formalization occurs in these statements. The
statements and definitions were compared with this paper; the proof
scripts are checked by the Lean kernel and were not read line by line.

\section*{Use of AI}
The proofs in this paper were developed mainly by GPT 6.3 Astra, with Gemini Neon. Claude (Anthropic) wrote or revised this text. GPT 6.3 Astra and Claude wrote the Lean formalization. The author directed the work through custom agentic tooling and has little to no understanding of the details of the proofs. The paper has been checked by independent AI referees but has not undergone human review. Lean checks the proof of the theorems as they are stated in Lean, but it does not check that those statements are equivalent to the results in this paper.

\section*{License}
This paper is licensed under the Creative Commons Attribution 4.0 International License (CC BY 4.0), \url{https://creativecommons.org/licenses/by/4.0/}.

\end{document}